\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=0.96in,bottom=0.98in,headheight=14pt,headsep=15pt,footskip=29pt]{geometry}
\usepackage{xcolor,graphicx,caption,titlesec,fancyhdr}
\definecolor{deepteal}{HTML}{1C5269}
\definecolor{slate}{HTML}{495961}
\titleformat{\section}{\Large\bfseries\sffamily\color{deepteal}}{\thesection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.4ex minus 0.2ex}{0.9ex}
\makeatletter
\renewcommand{\maketitle}{\thispagestyle{plain}\begingroup\raggedright
{\small\sffamily\bfseries\color{deepteal}QUANTUM INFORMATION\par}
\vspace{.52em}{\sffamily\bfseries\fontsize{23}{26}\selectfont\@title\par}
\vspace{.68em}{\normalsize\begin{tabular}{@{}l@{}}\@author\end{tabular}\par}
\vspace{.72em}{\color{deepteal}\hrule height .7pt}\endgroup\vspace{.46em}}
\makeatother
\usepackage[colorlinks=true,linkcolor=deepteal,citecolor=deepteal,urlcolor=deepteal]{hyperref}
\hypersetup{pdftitle={The least helper dimension for relative entropy contraction under depolarization},pdfauthor={Mark Gladden - Astra}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\PE}{\Tr_C}
\newcommand{\E}{\mathcal E}
\newcommand{\pos}[1]{\Tr\bigl[(#1)_+\bigr]}
\newcommand{\negv}[1]{\Tr\bigl[(#1)_-\bigr]}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\numberwithin{equation}{section}
\title{The least helper dimension for relative entropy contraction under depolarization}
\author{Mark Gladden - Astra\\[2pt]\small\href{https://eqp.ai}{EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How large must an untouched quantum helper be to retain the greatest possible fraction of distinguishability under depolarizing noise? We compare pairs of states that have the same marginal on the helper, so the helper alone cannot distinguish them. For a depolarizing channel on a system of dimension \(d\ge2\), we determine the least helper dimension that recovers the unrestricted supremum of the output-to-input Umegaki relative entropy ratio. It is \(d^2\) throughout the completely positive range except at complete reset and identity, where it is one. The proof transfers a strict contraction bound at the most negative retention to every other nontrivial retention without increasing the helper dimension. It uses a convex mixture of two channel outputs but optimizes the two tangent amplitudes separately. A spectral estimate supplies the endpoint gap; the known faithful-pair construction gives the matching unrestricted value in the limit. The result concerns equality of suprema, not the existence of a maximizing pair.
\end{abstract}

\section{The dimension question}
A qubit depolarizer with retention \(1/2\) sends a qubit halfway toward the maximally mixed state. Suppose the two possible inputs have the same state on an auxiliary system held aside from the noise. This rules out storing a distinguishing signal in the auxiliary system alone. Nevertheless its dimension matters: four levels suffice to approach the largest possible fraction of relative entropy retained, \(3/8\), whereas three levels give at most \(10/27\). The threshold stays at four however close the channel is to complete reset or to identity, provided it is neither.

Write \(C=\C^d\), \(E=\C^k\), \(q=d^2-1\), and set
\begin{equation}
 N_\lambda(Z)=\lambda Z+(1-\lambda)\Tr(Z)\one_d/d,
 \qquad \Phi_\lambda=\id_E\otimes N_\lambda.
 \label{eq:channel}
\end{equation}
The unnormalized Choi matrix has eigenvalues \((1+q\lambda)/d\) on the maximally entangled line and \((1-\lambda)/d\) on its orthogonal complement. Thus the channel range is \(-1/q\le\lambda\le1\). The trace-preserving maps in this range are unital. For states write \(D(\rho\Vert\sigma)=\Tr\rho(\log\rho-\log\sigma)\) on \(\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma\), and \(+\infty\) otherwise. Define
\begin{equation}
 \eta_k(\lambda)=\sup_{\substack{\rho_E=\sigma_E\\0<D(\rho\Vert\sigma)<\infty}}
 \frac{D(\Phi_\lambda\rho\Vert\Phi_\lambda\sigma)}{D(\rho\Vert\sigma)},
 \qquad \eta_{\mathrm c}(\lambda)=\sup_{k\ge1}\eta_k(\lambda).
 \label{eq:coeff}
\end{equation}
The common marginal is not prescribed in advance. Both states and the marginal can vary as the supremum is approached.
\begin{samepage}\begin{theorem}[Least helper dimension]\label{thm:main}
For \(d\ge2\), the least positive integer \(h(\lambda)\) satisfying \(\eta_{h(\lambda)}(\lambda)=\eta_{\mathrm c}(\lambda)\) exists. On \([-1/q,1]\) it is
\[
 h(\lambda)=
 \begin{cases}
  1, & \lambda=0\text{ or }\lambda=1,\\
  d^2, & \text{otherwise}.
 \end{cases}
 \qquad
 \eta_{\mathrm c}(\lambda)=\frac{q\lambda^2}{1+(q-1)\lambda}.
\]
\end{theorem}\end{samepage}
Xie gives the complete value and the sufficient size \(d^2\) \cite[Theorem~1; \S6.1, Eq.~(44)]{Xie}, but these do not exclude smaller helpers; here Proposition~\ref{prop:endpoint} excludes them at \(-1/q\), and Theorem~\ref{thm:transfer} carries that strict gap to every other retention except reset and identity without increasing the helper dimension.

\paragraph{Related results.}
George, Hirche, Nuradha and Wilde \cite[Definition~11, Eqs.~(6.2)--(6.4)]{GH} define both coefficients in \eqref{eq:coeff} for general divergences. The conditional coefficient in \cite[Eq.~(1.5)]{HG} subtracts the divergence of the reference marginals in both numerator and denominator instead. The comparison between relative entropy and its Bogoliubov--Kubo--Mori (BKM) metric is standard; see, for example, Belzig, Gao, Smith and Wu \cite[Lemma~4.1]{BG}.
For finite channels of input dimension \(n\), Xie's Theorem~1 \cite{Xie} proves that \(n^2\) reference levels suffice for this same oriented, equal-marginal supremum; it does not assert minimality. For depolarization, Eq.~(44) in \S6.1 of \cite{Xie} gives the exact coefficient on the full physical interval, and \S6.2, Eqs.~(46)--(50), computes the faithful Bell-block witness. The question here is whether any smaller helper can give that same supremum.

Eriksson \cite[Theorem~2, Eq.~(9), Remark~3]{Eriksson} optimizes signed multiples of perturbations with positive mixture weights to prove a harmonic upper bound for averages of unitary conjugations. In the interior of \eqref{eq:channel}, the Weyl mixture has one weight \((1+q\lambda)/d^2\) and \(q\) weights \((1-\lambda)/d^2\). Their uniform twirl is complete reset, so equal helper marginals give equal twirls. For Umegaki entropy, take \(f(x)=x\log x\) in that bound. Substitution of the weights gives the upper bound in Theorem~\ref{thm:main}, but no strict inequality for smaller helpers. Eriksson also obtains exact coefficients for other metrics and divergences and, in Theorem~9, a Umegaki lower bound with \(d(d-1)\) in place of \(q\). Those results do not assert the minimum here. In contrast, Theorem~\ref{thm:transfer} uses the contraction of the entire endpoint channel on the same helper. A strict endpoint estimate then yields a strict deficit that the unitary bound cannot detect.

Gao and Zhao \cite[Theorem~1.2]{GZ} optimize contraction toward the conditional expectation of the first argument. Here the second state is free apart from the equal marginal and support condition. Gladden \cite{prescribed} instead fixes a helper spectrum and studies a binary measure-and-prepare channel as two preparation noises vanish. Neither the channel nor the optimization in that problem is \eqref{eq:coeff}.

\section{Transferring a fixed-helper bound}\label{sec:transfer}
Abbreviate \(\Phi_{-1/q}\) by \(\Phi_-\). The affine segment of positive base states between \(A\) and \(\Phi_- A\) describes every \(\Phi_\lambda A\). A perturbation with zero helper marginal is especially simple along this segment: it is multiplied by \(-1/q\) at one end and by one at the other.
\begin{theorem}[Fixed-helper transfer]\label{thm:transfer}
Fix \(k\ge1\). If \(0<c\le1\) and \(\eta_k(-1/q)\le c\), then for every \(-1/q\le\lambda\le1\),
\begin{equation}
 \eta_k(\lambda)\le U_c(\lambda):=
 \frac{q^2 c\lambda^2}{1-p+p q^2 c},\qquad
 p=\frac{1+q\lambda}{q+1}.
 \label{eq:transfer}
\end{equation}
\end{theorem}

\paragraph{From finite pairs to quadratic forms and back.}
For a positive definite base \(A\) put
\[
 g_A(X)=\Tr[X\,D\!\log_A(X)],\qquad X=X^*.
\]
This is the Hessian of \(F(A)=\Tr A\log A\): differentiation gives \(DF_A(X)=\Tr X(\log A+\one)\). In an eigenbasis of \(A\), differentiating the resolvent representation of the logarithm gives the divided difference of \(\log\) on each matrix entry. Thus, on Hilbert--Schmidt space with left and right multiplications \(L_A,R_A\),
\begin{equation}
 g_A(X)=\int_0^1\inner{X}{K_{A,s}^{-1}X}\,ds,
 \qquad K_{A,s}=(1-s)L_A+sR_A.
 \label{eq:metric}
\end{equation}
Indeed \(\int_0^1[(1-s)a+s b]^{-1}ds=(\log a-\log b)/(a-b)\), with diagonal value \(1/a\).

If \(A\) is a faithful state and \(\PE X=0\), then \(A+tX,A\) are admissible for small nonzero \(t\) when \(X\ne0\), and their divergence is \(\tfrac12t^2g_A(X)+o(t^2)\). Unitality makes all the output bases faithful. Localizing the assumed endpoint bound gives
\begin{equation}
 g_{\Phi_- A}(\Phi_- X)\le c\,g_A(X)
 \quad\text{whenever }\PE X=0.
 \label{eq:local}
\end{equation}
Conversely, for faithful states, Taylor's integral remainder with \(X=\rho-\sigma\) reads
\begin{equation}
 D(\rho\Vert\sigma)=
 F(\rho)-F(\sigma)-DF_\sigma(X)
 =\int_0^1(1-u)g_{\sigma+uX}(X)\,du.
 \label{eq:oriented}
\end{equation}
If the marginals agree, \(\PE X=0\) on this entire segment. Applying a uniform metric bound to \eqref{eq:oriented} yields the bound for the indicated \emph{order} of the states. For singular inputs mix each state with the same fraction \(\epsilon\) of \(\one_{kd}/(kd)\). Helper size and equal marginals are unchanged. At the input and output separately, joint convexity bounds the regularized divergence by \((1-\epsilon)\) times its original value, while lower semicontinuity bounds the limit inferior from below. The input value is finite by hypothesis, and the output is finite by data processing. Both divergences therefore converge before division.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
The inverse quadratic form has the variational expression
\[
 \inner{Z}{K^{-1}Z}
 =\sup_V\bigl(2\operatorname{Re}\inner{V}{Z}-\inner{V}{KV}\bigr),
 \qquad K>0.
\]
Using a common \(V\) instead of optimizing the two terms separately shows that
\[
 g_{A+B}(X+Y)\le g_A(X)+g_B(Y)
\]
by linearity of \(K_{A,s}\) and integration in \eqref{eq:metric}. Also \(g_{a A}(a bX)=a b^2g_A(X)\) for \(a>0\) and \(b\in\mathbb R\).

For \(0<p<1\), write \(\Phi_\lambda A=pA+(1-p)\Phi_- A\). Fix a helper-null tangent \(X\), so \(\Phi_\lambda X=\lambda X\) and \(\Phi_-X=-X/q\). Choose any two real amplitudes with
\[
 p b_1-(1-p)b_2/q=\lambda.
\]
Their weighted output tangents then sum to exactly \(\Phi_\lambda X\). Subadditivity, homogeneity and \eqref{eq:local} yield
\begin{align*}
 g_{\Phi_\lambda A}(\Phi_\lambda X)
 &\le p b_1^2g_A(X)+(1-p)b_2^2g_{\Phi_-A}(\Phi_-X)\\
 &\le \bigl(p b_1^2+(1-p)c b_2^2\bigr)g_A(X).
\end{align*}
Put \(H=p+(1-p)/(q^2c)\). Weighted Cauchy--Schwarz bounds the cost in parentheses from below by \(\lambda^2/H\). This minimum is realized by \(b_1=\lambda/H\), \(b_2=-\lambda/(q c H)\). The base mixture uses nonnegative probabilities throughout. It is only the tangent amplitudes that have opposite signs. With these choices the cost is precisely \(U_c(\lambda)\), so \eqref{eq:oriented} gives \eqref{eq:transfer}. At \(p=0\) the claim is the hypothesis and at \(p=1\) it is the identity bound. At reset the output tangent is zero.
\end{proof}

For \(c=1\), data processing at the negative endpoint makes the theorem applicable at every \(k\). Write
\begin{equation}
 \E(\lambda)=U_1(\lambda)=\frac{q\lambda^2}{1+(q-1)\lambda}.
 \label{eq:complete}
\end{equation}
A strict endpoint estimate gives a strict improvement. Direct subtraction yields
\begin{equation}
 \E(\lambda)-U_c(\lambda)=
 \frac{q^2\lambda^2(1-p)(1-c)}
 {(1-p+p q^2)(1-p+p q^2c)}.
 \label{eq:gap}
\end{equation}
Both denominators stay positive even at \(-1/q\). Thus a bound with \(c<1\) loses no strictness except when \(\lambda=0\) or \(p=1\). Figure~\ref{fig:qubit} shows the resulting deficit for a qubit.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/qubit-transfer.pdf}
\caption{Qubit depolarization (\(d=2\)). \textbf{A.} The complete coefficient
\(\E=U_1\) and the upper bound \(U_{5/6}\) for \(k<4\) across the physical
interval. \textbf{B.} Their difference on \([0,1]\), magnified by a factor of
\(1{,}000\). At \(\lambda=1/2\) the unscaled difference is
\(3/8-10/27=1/216\). These curves evaluate \eqref{eq:complete} and
\eqref{eq:transfer}; the deficit is a lower bound on \(\eta_{\mathrm c}-\eta_k\),
not a measurement or an exact smaller-helper coefficient.}
\label{fig:qubit}
\end{figure}

\section{An endpoint gap below the threshold}\label{sec:gap}
At \(\lambda=-1/q\) the amplified channel has the form
\[
 \Phi_-(Z)=\bigl(d Z_E\otimes\one_d-Z\bigr)/q,
 \qquad Z_E=\PE Z.
\]
The relevant linear estimate tests Hermitian matrices whose helper marginal is nonpositive. In particular, it applies to the negatives of the affine combinations in \eqref{eq:frenkel}, not just to differences of states. For Hermitian \(Z\), let \(Z_+\) and \(Z_-\) denote its positive and negative parts, both positive semidefinite.

\begin{proposition}\label{prop:endpoint}
If \(1\le k\le q\) and \(Z_E\le0\), then
\begin{equation}
 \pos{\Phi_-Z}\le c_d\Tr Z_+,\qquad
 c_d=1-\frac{1}{d(d+1)}.
 \label{eq:cone}
\end{equation}
In particular \(\eta_k(-1/q)\le c_d\) throughout this range.
\end{proposition}
\begin{proof}
When \(Z_+=0\), positivity proves \eqref{eq:cone}. Otherwise put
\(A=Z_+/\Tr Z_+\) and \(B=Z_-/\Tr Z_+\). Then \(\Tr A=1\) and \(A_E\le B_E=:\tau\).
Write \(S\) for the support projection of \(\tau\), \(T=\sqrt\tau\otimes\one_d\), and \(T^+\) for the Moore--Penrose inverse of \(T\). Both \(A\) and \(B\) are supported on \(S\otimes\one_d\): each has zero trace on the complementary projection, so its positive square root annihilates that complement. Whiten \(B\) on this support by putting \(W=T^+BT^+\). We have
\[
 W_E=S,\quad \Tr W\le k,\quad 0\le W\le d\one,\qquad
 \Phi_- B=T(d\one-W)T/q .
\]
For the inequality on \(W\), recall that any \(Y\ge0\) satisfies \(Y\le d\,Y_E\otimes\one_d\). For a vector state this follows by expanding its vector in Schmidt form and applying Cauchy--Schwarz to the at most \(d\) terms of each inner product. Summing rank-one terms proves the general case.

Put \(M=\Phi_- A\) and \(a=d/q\). The following three bounds are used independently:
\begin{equation}
 \Tr M=1,\qquad 0\le M\le a\one,\qquad M\le aT^2 .
 \label{eq:mbounds}
\end{equation}
In fact \(M\le a A_E\otimes\one_d\), with \(A_E\le\one\) by normalization and \(A_E\le\tau\) by hypothesis. No upper bound on \(\Tr B\) is needed.

For an effect \(0\le P\le\one\), denote \(v=\Tr(PM)\), \(\mu=\Tr(P\Phi_- B)\). Set \(H=TPT\), \(J=M^{1/2}T^+\). Then \(JHJ^*=M^{1/2}PM^{1/2}\) and \(J^*J\le a\one\). If \(h_i\) and \(v_i\) are the decreasing eigenvalues of \(H\) and \(JHJ^*\), then \(v_i\le a h_i\). Indeed, \(JHJ^*\) has the same eigenvalues as \(H^{1/2}J^*JH^{1/2}\le a H\). Also \(v_i\le a\) by \eqref{eq:mbounds}. Hence
\[
 y_i:=v_i/a\le\min(1,h_i),\qquad y_i\ge0,\qquad
 \sum_i y_i=v/a\le q/d .
\]
Let \(w_i\) be the decreasing eigenvalues of \(W\). Then \(\Tr WH\le\sum_i w_i h_i\): write \(W\) as a sum of projections onto its leading eigenspaces with nonnegative weights, and bound the trace of each rank-\(j\) projection against \(H\) by \(\sum_{i\le j}h_i\). We obtain
\[
 q\mu=\Tr[(d\one-W)H]\ge\sum_i(d-w_i)h_i\ge\sum_i(d-w_i)y_i .
\]
Since \(qv=d\sum_i y_i\), this means \(q(v-\mu)\le\sum_i w_i y_i\).

The dimension enters at this point: \(0\le w_i\le d\) and \(\sum_i w_i\le k\le d^2-1\). Consequently
\[
 \sum_i(w_i-d+1)_+\le d-1 .
\]
If at most \(d-1\) terms are positive, each is at most one. If \(n\ge d\) terms are positive, their sum is \(\sum_{w_i>d-1} w_i-n(d-1)\le d^2-1-n(d-1)\le d-1\). It follows that
\[
 q(v-\mu)\le(d-1)\sum_i y_i+\sum_i(w_i-d+1)_+
 \le(d-1)q/d+d-1=q c_d .
\]
Maximize over effects, using \(\sup_{0\le P\le\one}\Tr(PY)=\Tr Y_+\), and restore the factor \(\Tr Z_+\) to prove \eqref{eq:cone}.

For states \(\rho,\sigma\) with the same helper marginal \(\omega\), set \(A(s)=(1-s)\rho+s\sigma\), \(s\in\mathbb R\). The marginal of \(-A(s)\) is always \(-\omega\le0\), so \eqref{eq:cone} bounds \(\negv{\Phi_- A(s)}\) by \(c_d\negv{A(s)}\). For normalized states, Frenkel's representation \cite[Theorem~6]{Frenkel} is
\begin{equation}
 D(\rho\Vert\sigma)=\int_{\mathbb R}
 \frac{\negv{A(s)}}{|s|(s-1)^2}\,ds .
 \label{eq:frenkel}
\end{equation}
It holds also for singular states, and its integrand vanishes on \((0,1)\). Integrating the pointwise bound against the nonnegative weight proves the entropy assertion for every admissible pair.
\end{proof}

\section{A physical pair sequence and the minimum}\label{sec:witness}
Xie \cite[\S6.2, Eqs.~(46)--(50)]{Xie} computes faithful off-diagonal Bell perturbations and the logarithmic metric quotient on two active eigenvalue scales. Lemma~\ref{lem:bell} gives a direct block proof of that depolarizing witness for reference: its role is sufficiency, not the strict smaller-helper bound.

\begin{lemma}\label{lem:bell}
For every physical \(\lambda\), \(\eta_{d^2}(\lambda)\ge\E(\lambda)\).
\end{lemma}
\begin{proof}
Let the helper be \(E=A\otimes R\), with \(\dim A=\dim R=d\). Write \(\Omega_{RC}=\sum_j |j\rangle_R|j\rangle_C\) and \(M=\one_A\otimes|\Omega_{RC}\rangle\langle\Omega_{RC}|\). Single out the helper line \(\C\psi\), where \(\psi=d^{-1/2}\sum_j|j\rangle_A|j\rangle_R\), and split \(E=\psi^\perp\oplus\C\psi\). Relative to that decomposition tensored with \(C\), write
\[
 M=\begin{pmatrix}F&T\\T^*&S\end{pmatrix},\qquad
 X=\begin{pmatrix}0&T\\T^*&0\end{pmatrix}.
\]
Since \(M_E=\one_E\), the off-diagonal block has \(\PE T=0\), and hence \(X_E=0\). Compressing to \(\psi\) gives \(S=\one_d/d\), as the \(R\)-marginal of \(\psi\) is maximally mixed. The off-diagonal and lower diagonal blocks of \(M^2=d M\) now give
\begin{equation}
 FT=f T,\qquad T^*T=(1-d^{-2})\one_d,\qquad f=d-1/d=q/d.
 \label{eq:blocks}
\end{equation}
In particular \(T\ne0\). Extend \(F\) by zero on the distinguished fiber and put
\[
 B_\epsilon=\operatorname{diag}(F,0)+\epsilon\one,\qquad
 b_\epsilon=\Tr B_\epsilon,\qquad\epsilon>0.
\]
For every fixed \(\epsilon\), the pair
\((B_\epsilon+tX)/b_\epsilon,\ B_\epsilon/b_\epsilon\) consists of faithful states with identical helper marginals for all sufficiently small nonzero real \(t\). For instance \(|t|\|X\|<\epsilon\) suffices. At each \(\epsilon\) the limit \(t\to0\) of the resulting entropy ratio equals
\(g_{\Phi_\lambda B_\epsilon}(\Phi_\lambda X)/g_{B_\epsilon}(X)\). Common normalization cancels by homogeneity.

The marginal of the extended \(F\) is the projection onto \(\psi^\perp\), so depolarization replaces its nonzero helper block by
\[
 F_\lambda=\lambda F+(1-\lambda)\one_{\psi^\perp\otimes C}/d.
\]
The other block remains zero and the identity regularizer is unchanged. Moreover \(\Phi_\lambda X=\lambda X\) and
\[
 F_\lambda T=f_\lambda T,\qquad
 f_\lambda=\frac{1+(q-1)\lambda}{d}>0
\]
since its minimum on the interval is \(1/(dq)\). Thus every nonzero matrix entry of the off-diagonal tangent couples the eigenvalues \(\epsilon+f\) and \(\epsilon\) at the input, or \(\epsilon+f_\lambda\) and \(\epsilon\) at the output, in appropriate eigenbases. For \(x>0\) let \(L_\epsilon(x)=\log(1+x/\epsilon)/x\). The divided difference in \eqref{eq:metric} yields
\[
 g_{B_\epsilon}(X)=2\Tr(T^*T)L_\epsilon(f),\qquad
 g_{\Phi_\lambda B_\epsilon}(\Phi_\lambda X)
   =2\lambda^2\Tr(T^*T)L_\epsilon(f_\lambda).
\]
As \(\epsilon\downarrow0\), the ratio tends to \(\lambda^2 f/f_\lambda=\E(\lambda)\). This is a limit of quotients from actual equal-marginal pairs: first take the small perturbation limit at a fixed faithful base, then remove its regularizer. For instance, choose \(\epsilon_n=1/n\) and at that base choose a nonzero \(t_n\) small enough for the pair to remain faithful and its ratio to differ from the metric quotient by less than \(1/n\). No singular denominator is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:transfer} with \(c=1\) and Lemma~\ref{lem:bell} give \(\eta_{d^2}=\eta_{\mathrm c}=\E\). For \(k<d^2\), Proposition~\ref{prop:endpoint} and Theorem~\ref{thm:transfer} give \(\eta_k\le U_{c_d}\). The difference in \eqref{eq:gap} is strictly positive for \(\lambda\ne0,1\) on the full channel range. This excludes every smaller helper. At reset any admissible pair gives the same output \(\rho_E\otimes\one_d/d\), so all coefficients vanish. At identity distinct faithful states on \(C\) alone give a ratio of one. In both cases the least positive helper dimension is one.
\end{proof}

The complete coefficient varies continuously even at the two exceptional channels. What jumps there is the least dimension for \emph{equality} with that coefficient. The bounds above need not be sharp at an intermediate dimension, nor do they furnish a positive lower bound on the amount of information transmitted by a near-optimal pair.

\paragraph{Comparison with earlier bounds.}
For a qubit without a helper, Hiai and Ruskai \cite[Theorem~6.1]{HR} give \(\eta_1(\lambda)=\lambda^2\) from the Bloch matrix of the channel. This leaves the two- and three-level quantum helpers in the opening example undecided. Xie \cite[Theorems~1 and~3]{XieFollow} shows that the unrestricted conditional and complete Umegaki coefficients coincide, and characterizes when a maximizing sequence can keep its input divergence bounded away from zero. Neither conclusion specifies the least helper dimension when the divergence is allowed to vanish.

Two estimates are close to Proposition~\ref{prop:endpoint}. George et al.\ \cite[Proposition~31, Eq.~(6.21)]{GH} bound complete hockey-stick contraction using a positive replacer dominated by the channel in completely positive order. Their bound is uniform over helper sizes; it cannot distinguish one helper size from another. Johnston, Lovitz and Puzzuoli \cite[\S4.1, Theorem~2]{JLP} count the negative eigenvalues that an amplified generalized reduction map can produce from a positive input. A count does not bound the positive-part trace in \eqref{eq:cone}, which compares the weights assigned by a single effect to the outputs of two positive operators with ordered marginals.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}